\documentclass[11pt,a4paper]{article}
\usepackage{amsmath,amssymb,amsthm,url}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\author{Xiao Yichen\\[3pt]\small Independent Researcher\\\small ORCID 0009-0004-8474-7298}
\date{}
\ifdefined\pdfglyphtounicode
\pdfglyphtounicode{parenleftbig}{0028}
\pdfglyphtounicode{parenleftBig}{0028}
\pdfglyphtounicode{parenleftbigg}{0028}
\pdfglyphtounicode{parenleftBigg}{0028}
\pdfglyphtounicode{parenrightbig}{0029}
\pdfglyphtounicode{parenrightBig}{0029}
\pdfglyphtounicode{parenrightbigg}{0029}
\pdfglyphtounicode{parenrightBigg}{0029}
\pdfglyphtounicode{bracketleftbig}{005B}
\pdfglyphtounicode{bracketleftBig}{005B}
\pdfglyphtounicode{bracketleftbigg}{005B}
\pdfglyphtounicode{bracketleftBigg}{005B}
\pdfglyphtounicode{bracketrightbig}{005D}
\pdfglyphtounicode{bracketrightBig}{005D}
\pdfglyphtounicode{bracketrightbigg}{005D}
\pdfglyphtounicode{bracketrightBigg}{005D}
\pdfglyphtounicode{floorleftbig}{230A}
\pdfglyphtounicode{floorleftBig}{230A}
\pdfglyphtounicode{floorleftbigg}{230A}
\pdfglyphtounicode{floorleftBigg}{230A}
\pdfglyphtounicode{floorrightbig}{230B}
\pdfglyphtounicode{floorrightBig}{230B}
\pdfglyphtounicode{floorrightbigg}{230B}
\pdfglyphtounicode{floorrightBigg}{230B}
\pdfglyphtounicode{ceilingleftbig}{2308}
\pdfglyphtounicode{ceilingleftBig}{2308}
\pdfglyphtounicode{ceilingleftbigg}{2308}
\pdfglyphtounicode{ceilingleftBigg}{2308}
\pdfglyphtounicode{ceilingrightbig}{2309}
\pdfglyphtounicode{ceilingrightBig}{2309}
\pdfglyphtounicode{ceilingrightbigg}{2309}
\pdfglyphtounicode{ceilingrightBigg}{2309}
\pdfglyphtounicode{braceleftbig}{007B}
\pdfglyphtounicode{braceleftBig}{007B}
\pdfglyphtounicode{braceleftbigg}{007B}
\pdfglyphtounicode{braceleftBigg}{007B}
\pdfglyphtounicode{bracerightbig}{007D}
\pdfglyphtounicode{bracerightBig}{007D}
\pdfglyphtounicode{bracerightbigg}{007D}
\pdfglyphtounicode{bracerightBigg}{007D}
\pdfglyphtounicode{angbracketleftbig}{27E8}
\pdfglyphtounicode{angbracketleftBig}{27E8}
\pdfglyphtounicode{angbracketleftbigg}{27E8}
\pdfglyphtounicode{angbracketleftBigg}{27E8}
\pdfglyphtounicode{angbracketrightbig}{27E9}
\pdfglyphtounicode{angbracketrightBig}{27E9}
\pdfglyphtounicode{angbracketrightbigg}{27E9}
\pdfglyphtounicode{angbracketrightBigg}{27E9}
\fi
\title{Cross edges between two induced perfect matchings}
\newcommand{\NameElStroke}{\pdfliteral direct {/Span << /ActualText <FEFF0142> >> BDC}\l\pdfliteral direct {EMC}}
\begin{document}
\maketitle
\begin{abstract}
Let a graph with no $K_4$ have a fixed vertex partition in which each side induces a perfect matching of $n$ edges. Suppose its independence number is $n$. For $n\ge2$ the least possible number of edges between the sides is $6n$ for even $n$ and $6n+2$ for odd $n$. We classify equality and obtain the minimum for connected graphs with its equality cases. If there are $6n+d$ cross edges, all but at most $16d$ vertices belong to eight-vertex components of a specified type, with isomorphisms respecting the given partition. The constant is sharp. For a local problem on oriented graphs we bound both order and size under two additional neighbourhood assumptions.\par\smallskip\noindent\textit{Keywords.} induced matching, independence number, stability, extremal graph theory.
\end{abstract}
\section{The problem}
Consider a finite simple graph $G$ with a specified partition $A,B$. Each side induces exactly $n$ disjoint edges, with no isolated vertices. Call these edges \emph{pairs}. Assume $G$ contains no $K_4$ and its independence number satisfies $\alpha(G)\le n$. In fact $\alpha(G)=n$, since one may take one vertex from each pair on a side. We count only the edges between the two sides and denote this number by $m$.

\begin{theorem}\label{main}
There is no example with $n=1$. For every $n\ge2$ the minimum is
\[
                      m=6n+2\mathbf 1_{\{n\ {\rm odd}\}} .
\]
If $G$ is required to be connected, the minimum is
\[
      m=6n+D(n),\qquad D(n)=\frac n2-1+\frac32\mathbf 1_{\{n\ {\rm odd}\}}.
\]
For the first minimum, every extremal graph is a disjoint union of copies of the eight-vertex graph defined in Section~\ref{blocks} and, precisely when $n$ is odd, one copy of the twelve-vertex graph there. For the connected minimum, take the same components and join them along any tree with one cross edge for each tree edge. The endpoint choices are arbitrary. These descriptions allow relabeling within each side and interchanging the two sides of a component.
\end{theorem}

\begin{theorem}\label{stab}
For $d=m-6n$, at most $16d$ vertices lie outside components isomorphic, with the specified partition, to the eight-vertex graph. Equality holds precisely when the other components are $d$ disjoint pairs of eight-vertex graphs, each pair joined by one cross edge.
\end{theorem}

A partition into induced matchings is an exact defective coloring with defect one. The use of perfect matching contraction in this setting is due to Yuan and Wang, as recorded in \cite[Lemma 4]{CLM}. We keep the matching fixed and also keep track of the incidences inside every pair of contracted vertices.

The dissociation number is the maximum order of an induced subgraph with maximum degree at most one. Here it equals $2n$, since each side realizes this size and any larger such subgraph contains an independent set of size greater than $n$. The maximum size of an induced matching is $n$ for the same reason. Thus the graphs lie in equality cases of inequalities (3), (4) and (6) in \cite{BPPR}. The additional constraints in our problem concern the partition, $K_4$ and the edge count.

The small graphs themselves belong to familiar Ramsey classes. After complementation the eight-vertex graph is triangle-free with independence number at most three. The twelve-vertex graph has no clique or independent set of order four. Both classes are catalogued by McKay \cite{M}. Our classification concerns the marked partitions and the extremal assemblies of arbitrary order.
\section{Two small graphs and a covering criterion}
\label{blocks}
The four possible edges between an $A$-pair $U$ and a $B$-pair $V$ form a \emph{cell}. No cell is full, since a full cell gives a $K_4$. Conversely every $K_4$ would come from a full cell. Write $U\to V$ if one vertex of $U$ is adjacent to both vertices of $V$. Such a vertex is unique. Call it the representative of $U$ for $V$. An arrow describes adjacency in an undirected graph.

\begin{lemma}\label{cover}
A selection of $j$ vertices from distinct pairs on one side must collectively have both vertices of at least $j$ opposite pairs among its neighbors. Conversely, this condition for every such selection on a fixed side implies $\alpha(G)\le n$.
\end{lemma}
\begin{proof}
Take one nonneighbor of the selection from every incompletely covered opposite pair. This extends it to a largest possible independent set with exactly the selected vertices on the fixed side.
\end{proof}

In particular each individual vertex represents its pair for at least one opposite pair. The two vertices of a pair must have different targets. This excludes $n=1$.

For each construction below, specify two targets for every pair, one for each vertex, and include all the required edges. A cell with arrows in both directions has three edges. A unidirectional cell initially has two.

\paragraph{Eight vertices.}
Each pair has both opposite pairs as targets. There are twelve cross edges. If two chosen vertices on one side target the same pair, the two vertices in the remaining opposite pair target their respective pairs, so both are covered. Lemma~\ref{cover} gives independence number two.

\paragraph{Twelve vertices.}
Label the pairs on each side by $0,1,2$. Use the following target sets on both sides,
\[
                  0\mapsto\{0,1\},\qquad 1,2\mapsto\{1,2\}.
\]
Write $a_{ij}$ for the vertex of $A_i$ targeting $B_j$, and $b_{ji}$ for the vertex of $B_j$ targeting $A_i$. Add the single edge $a_{01}b_{21}$ in the otherwise empty cell $A_0B_2$. There are five bidirectional cells, two unidirectional ones and this single edge, for a total of twenty.

To check Lemma~\ref{cover}, take vertices on side $A$. Two different targets suffice. Two vertices targeting $B_2$ also cover $B_1$. For a repeated target $B_1$, the pairs of origin $0,1$ also cover $B_0$, and $0,2$ or $1,2$ also cover $B_2$, using the additional edge for $0,2$. In a selection from all three pairs the last two already cover $B_1,B_2$. Either $a_{00}$ covers $B_0$, or $a_{01}$ hits $b_{00}$ while either vertex of $A_1$ hits $b_{01}$. This proves the claim.

We call the two graphs the eight- and twelve-vertex blocks. Disjoint unions and the tree constructions in Theorem~\ref{main} satisfy the hypotheses. Adding a cross edge along a tree preserves the independence bound and creates only a singleton cell. Counting tree edges gives the stated upper bounds.
\section{Pairs of degree two}
Form the simple bipartite graph $H$ on the $2n$ pairs, with one edge per nonempty cell. It is connected precisely when $G$ is connected. Let $e$ denote its size and $s$ the number of vertices of degree at least three. These vertices will be called high. Every degree in what follows refers to $H$ unless otherwise specified.

By Lemma~\ref{cover} every pair has at least two outgoing arrows. Each nonempty cell has at least one more edge than its number of arrows. Hence
\begin{equation}\label{budget}
        \delta(H)\ge2,\qquad m\ge4n+e,\qquad
        s\le2(e-2n)\le2(m-6n).
\end{equation}
At equality in $m\ge4n+e$ every vertex of $G$ has a unique target. Every nonempty cell is bidirectional with three edges, unidirectional with two incident edges, or a single edge. In particular a cell consisting of two disjoint edges is excluded.

\begin{lemma}\label{low}
If two degree-two pairs share a neighbor, they have the same two neighbors and the four cells between them and their neighbors are bidirectional. No pair has three neighbors of degree two.
\end{lemma}
\begin{proof}
Each degree-two pair has arrows to both its neighbors, from different representatives. Let $U,V$ have common neighbor $W$. Choose their representatives for $W$. Each has at most one neighbor on the opposite side outside $W$, since the other vertex of the same pair covers the other target and full cells are forbidden. Lemma~\ref{cover} forces the two further neighbors to be the two different vertices of a common pair $W'$. Those vertices then represent $W'$ for $U$ and $V$ respectively. Interchanging $W,W'$ proves the bidirectionality assertion. With three degree-two neighbors of $W$, the further neighbors just found would be three pairwise distinct vertices of the same pair.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{stab}]
Remove all components of $H$ consisting of a four-cycle. Lemma~\ref{low} identifies these with the isolated eight-vertex blocks of $G$. A path on four distinct degree-two vertices forces such a component, by applying the lemma to the first and third vertices. Hence the remaining degree-two vertices induce paths on at most three vertices each. Each path sends two edges to high vertices. Each high vertex can receive at most two by the lemma, so there are at most $s$ paths. At most $4s\le8d$ pairs remain. Restoring both vertices of each gives the required bound.

For equality, every high vertex has degree three and is adjacent to two degree-two vertices. Every path has three vertices. Its endpoints have the same outside neighbor by Lemma~\ref{low}. Thus each path and its high neighbor give a four-cycle of bidirectional cells. These cells use all the arrows, since equality holds throughout \eqref{budget}. The remaining edges of $H$ form a matching between the high vertices and correspond to singleton cells. This yields exactly the components claimed. The converse follows by counting.
\end{proof}
\section{Removing a block}
We prove the connected assertion of Theorem~\ref{main} by induction. First record that every component of an admissible graph is balanced and satisfies the same independence bound for its own parameter. Indeed a component with $a,b$ pairs on the two sides has independence number at least $\max(a,b)$. Summing over components forces $a=b$ in each and equality in these bounds.

Suppose we can remove an eight-vertex block so that the remaining graph has independence number at most $n-2$. This is possible whenever Lemma~\ref{low} applies to two degree-two pairs. Any independent set of the remaining graph can then be extended by one vertex from each of these two pairs on the same side.

Let the remainder have $j$ components of parameters $n_i$, of which $o$ are odd. Each component must meet the removed block by at least one cross edge. By induction,
\[
        m-6n\ge j+\sum_i D(n_i)=(n-2)/2+3o/2\ge D(n).
\]
The base case is $n=2$, when $H$ is a four-cycle and removing the eight-vertex block leaves the empty graph. Equality forces $o=\mathbf 1_{\{n\ {\rm odd}\}}$, equality in every component and exactly one edge of attachment per component. This is precisely the claimed tree construction.

We may now suppose no two degree-two pairs share a neighbor. Each degree-two pair has a high neighbor, since otherwise two degree-two pairs would have it as common neighbor. These high neighbors can be chosen distinctly. Thus $2n-s\le s$ and \eqref{budget} gives $m-6n\ge\lceil n/2\rceil$. This is strict relative to the required bound when $n$ is even. For equality with $n$ odd we need
\[
             n\le s\le n+1,\quad e-2n=(n+1)/2,\quad m=4n+e.
\]
If $s=n$, each degree-two pair has exactly one high neighbor, since no high pair has two degree-two neighbors. The other neighbor must then give a perfect matching on an odd number of degree-two pairs. This is impossible. Hence $s=n+1$, all high pairs have degree three, and there are $n-1$ degree-two pairs. We use the unique target and cell properties following \eqref{budget} from this point on.
\section{Adjacent pairs of degree two}
Suppose $U,W$ are adjacent degree-two pairs, with respective other neighbors $R,L$. Thus $R,L$ are high, $U,L$ are on the left and $W,R$ are on the right. The cell $UW$ is bidirectional. The cells $UR$ and $WL$ have arrows out of $U$ and $W$.

They cannot have exactly one reverse arrow. For example, if $R\to U$ but $L$ does not target $W$, select the representatives of $R,W$ for $U$. The selected vertex in $W$ has no neighbor on the opposite side outside $U$. The one in $R$ has no second target. This contradicts Lemma~\ref{cover}.

If both arrows are reversed as well, make the same selection. Apart from $U$, the selection can only cover $L$ jointly. Thus the representative of $R$ for $U$ must be adjacent to the vertex of $L$ not targeting $W$. By symmetry the representative of $L$ for $W$ must be adjacent to the vertex of $R$ not targeting $U$. These two disjoint edges force a third edge in $LR$. By uniqueness of targets, the third edge joins the two remaining representatives, those not targeting $W$ or $U$. The four cells now make an eight-vertex block. Its removal is valid because the two endpoints of the missing edge in $UW$ have no neighbors outside this block and can extend any independent set of the remainder. The preceding induction applies.

It remains to consider two unidirectional cells $U\to R$ and $W\to L$. Each of $R,L$ must target its two remaining neighbors. Any cell from them to an outside pair has only the arrow pointing out. Indeed if an outside pair also targets $R$, use its representative and the representative of $U$ for $R$. A further pair covered jointly would have to be $W$, which has no outside neighbors. The same argument works for $L$.

If $LR$ is nonempty it is bidirectional. The number of cross edges incident with the four pairs, counted once each, is then $3+2+2+3+2+2=14$. Otherwise it is $3+2+2+4\cdot2=15$.

The missing edge in $UW$ still lets us extend every independent set of the remainder by two. The remainder is nonempty as $n$ is odd. We claim it is connected. Otherwise $L$ and $R$ can choose representatives targeting different components, since each has an outside target and their targets together meet every component. These two representatives are nonadjacent, for if $LR$ exists they are precisely its missing edge. Add the vertex of $U$ targeting $W$. It has no neighbor in $R$, so the three chosen vertices are independent. In each component of the remainder we can take a whole side, one vertex per pair, avoiding their outside neighbors. Indeed the only contacts from the three vertices go to the two different target components, each on just one side. We obtain $3+n-2>n$ independent vertices, a contradiction.

By balance, a nonempty remainder has parameter at least two. Induction on this connected remainder and the cost of at least fourteen edges contradict equality, since $12+D(n)-D(n-2)=13$.
\section{The unique remaining odd block}
If no two degree-two pairs are adjacent, then $2(n-1)\le n+1$, since each high pair can meet at most one degree-two pair. Thus $n=3$ and $H$ is $K_{3,3}$ minus a single edge. Relabel its missing cell $A_0B_0$. The notation $a_{ij},b_{ji}$ again refers to the arrows in these new labels.

Suppose a cell incident with a degree-two pair is unidirectional. By symmetry take $A_0\to B_1$ without the reverse arrow. Then $a_{02}$ has no neighbor on the opposite side outside $B_2$. No other left pair can target $B_2$ by Lemma~\ref{cover}. Thus $A_1,A_2$ each target $B_0,B_1$. If $B_2$ did not target $A_0$, then $a_{01}$ would have no opposite-side neighbor outside $B_1$, so the same covering argument would preclude either of the other left pairs from targeting $B_1$. Hence $B_2$ targets $A_0$ and one other pair, say $A_1$. Both $B_0$ and $B_1$ target $A_1,A_2$. Write $D$ for a bidirectional cell, $L,R$ for arrows out of the left and right respectively, and $*$ for a singleton. The array is
\[
 \begin{array}{c|ccc}
   & B_0&B_1&B_2\\\hline
 A_0& -&L&D\\
 A_1& D&D&R\\
 A_2& D&D&*
 \end{array}
\]
The selection $a_{01},a_{21}$ must cover $B_2$ in addition to $B_1$. This forces the singleton edge $a_{21}b_{21}$. The array is exactly the twelve-vertex block from Section~\ref{blocks}, after sending the current left pairs to the old right pairs in order $0,1,2$ and the current right pairs to the old left pairs in order $2,1,0$.

Finally suppose all four cells incident with a degree-two pair are bidirectional. For $i=1,2$ let $A_i$ target $B_j$ in addition to $B_0$ and let $B_k$ be the other high right pair. The selection $a_{0j},a_{ij}$ must cover $B_k$ as well. Its first vertex meets only $b_{k0}$ there. Thus if $A_iB_k$ is a singleton its edge avoids $b_{k0}$. If there is an arrow from $B_k$ to $A_i$, again $b_{k0}$ has no neighbor in $A_i$. In $A_iB_j$ the vertex $b_{j0}$ meets just $a_{ij}$ by uniqueness of targets. Consequently $b_{10}$ and $b_{20}$ together cover only $A_0$, contradicting Lemma~\ref{cover}.

This finishes the connected classification. For the unrestricted problem apply it to the balanced components. Each odd parameter costs at least two extra edges, with equality only for parameter three. Each even parameter contributes zero extra edges only for parameter two. The parity of their sum now proves Theorem~\ref{main}. In the connected equality graphs the tree edges are precisely the bridges. Every edge in either block belongs to a triangle except the possible singleton, whose removal leaves the block connected.
\section{An application to oriented neighborhoods}
An oriented graph has at most one directed edge between two distinct vertices and has no loops. Neighborhoods without qualification refer to adjacency in the underlying graph. In oriented Ramsey theory one often decomposes a graph by a chosen vertex, as in \cite[Lemma 2.3]{IRW}. Small extremal configurations avoiding a transitive tournament on four vertices are studied in \cite{K}. We give a local edge count under two matching conditions.

\begin{corollary}
Let $a\ge3$. Let an oriented graph have independence number at most $a$ and contain no transitive tournament on four vertices. Suppose the out-neighborhood of a vertex $x$ induces a graph $J$ containing adjacent vertices $y,z$. Suppose that within $J$ each of the two neighborhoods of $y,z$ induces a perfect matching of $a$ edges with no other edges. Then the graph has at least $4a$ vertices and at least
\[
                 16a-10+2\mathbf1_{\{a\ {\rm even}\}}
\]
arcs. Both bounds can hold with equality at the same time.
\end{corollary}

\begin{proof}
Every triangle of $J$ is cyclic, since a transitive triangle extends with $x$ to a forbidden tournament. Thus $J$ is $K_4$-free, as a tournament on four vertices has a vertex with at least two out-neighbors and hence a transitive triangle.

Within $J$ the vertices $y,z$ have a unique common neighbor $w$, the mate of $z$ in the neighborhood of $y$. Removing the central triangle from the union of their neighborhoods leaves two disjoint sides of $n=a-1$ pairs each. The vertex $w$ has no neighbor on either side, so their union has independence number at most $n$. Apply Theorem~\ref{main}. The vertex count is at least $1+3+4n$. Besides the cross edges there are at least $4n+3$ arcs from $x$, three arcs on the central triangle, $2n$ matching edges and $4n$ edges to $y,z$. This gives the claimed counts.

To see sharpness, first orient the extremal disjoint union so that every triangle is cyclic. In each eight-vertex block the bidirectional cells form a four-cycle in the contracted graph. In a twelve-vertex block they give a four-cycle and a disjoint edge. Direct each four-cycle cyclically for the purpose of assigning roles. In each pair on it, the representative for the next pair is the tail of the matching arc, the other vertex the head. On the disjoint bidirectional cell give its two representatives opposite roles. This specifies every matching arc. For each representative orient its two edges to its target pair to complete a directed triangle. The prescriptions on a shared edge agree since the two representatives have opposite roles. The singleton belongs to no triangle and can be oriented arbitrarily.

Add a directed triangle $y,z,w$, joining $y$ to one side and $z$ to the other. Orient these edges to form a directed cycle with each corresponding matching arc. Finally direct edges from a new $x$ to all other vertices. Its out-neighborhood has only cyclic triangles, hence no transitive tournament of order three or four. The independence number is at most $n+1$, and both matching conditions hold. The construction has exactly the stated counts.
\end{proof}
\section*{Context and scope}
The given partition is related to exact defective colourings \cite{CLM} and to induced subgraphs of maximum degree one \cite{BPPR}. For the oriented application compare \cite{IRW,K}.
Krüger \cite[Example 1.7.4]{Kr} and Weigand \cite[pp.~16--17, 32]{Wei06} attribute the general edge bound for graphs without a four-clique to Fraughnaugh and Locke \cite{FL}. Weigand distinguishes sharpness at a given independence ratio from attainment at a prescribed order and independence number.

Both underlying graphs appear in McKay's catalogue \cite{M}, with complementation for the smaller graph. In Backelin's manuscript \cite{Ba19} they occur as the circulant with steps 1 and 2 on eight vertices and as graph C in Appendix~21, item [12,3]. Appendices 21 and 23 record total edge counts of 26 and 42 at orders 12 and 20, respectively, for the corresponding problems without a prescribed partition. For order 16 see McKay and Radziszowski \cite[Table 3]{MR}. We claim no priority for these graphs, these counts or the general lower bound. Our equality and stability questions retain the specified partition.
\section*{Coverage and review}
The partition is given and both sides induce perfect matchings. The application to oriented graphs is local. Its conclusion is a local counting theorem under two extra hypotheses. The finite certificates concern the specified small configurations. They do not certify the general equality analysis. There is no full formal proof.

\section*{Human and AI contributions}
Xiao Yichen set the research direction and objectives, organized the work, allocated computing resources, made interim research decisions, selected the result and managed dissemination.

OpenAI Codex contributed to the mathematical exploration and proof derivations, implementation, computational checks, literature searches and preparation of the manuscript.

The computations check the small constructions and enumerate cases under the stated support condition. The general arguments are on paper.

\end{document}